\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Percolation on the integers with regular couplings at the powers of two},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, continuity of the phase transition, isoperimetry on the cube, renormalization}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}

\newcommand{\dd}{\mathrm d}
\newcommand{\paperdoi}{10.5281/zenodo.25595369}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Percolation on the integers with regular couplings\\at the powers of two}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}

\begin{document}
\maketitle

\begin{abstract}
In independent percolation on \(\Z\), join \(x\) and \(y\) with probability \(1-e^{-\lambda J_{|x-y|}}\), where \(\sum_nJ_n<\infty\). Let \(J_n=0\) unless \(n\) is a power of two, and write \(J_{2^j}=2^{-j}u_j\). We show that for regular sequences there is no infinite cluster at the critical value \(\lambda_c\) if and only if \(u_j\to\infty\). Regular means that \(J_{2^j}\) is eventually nonincreasing, \(u_j\) is eventually nondecreasing, and \(J_{2^{j+1}}/J_{2^j}\) and \(\log(1/J_{2^j})/\log j\) have limits, the second possibly infinite. So \(u_j\) may grow as slowly as one likes, while on the hierarchical lattice the critical growth is \(\log j\). The reason is that on \(\Z\) two neighbouring blocks are also joined by shorter edges near their common end. At the other end of the scale the result covers \(J_{2^j}=j^{-b}\), where the case \(1<b<2\) is due to Hutchcroft, and \(J_{2^j}=\exp(-j^\gamma)\) with \(0<\gamma<1\). The proofs combine a renormalization with overlapping blocks, isoperimetry and concentration on the cube of binary digits, and a lemma on random subsets of the cube from which a further set of proportion of order \(1/m\) is removed, where \(m\) is the dimension.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(J=(J_d)_{d\ge1}\) with \(J_d\ge0\) and \(\sum_dJ_d<\infty\). For \(\lambda\ge0\) open each pair \(\{x,y\}\subset\Z\) independently with probability \(1-\exp(-\lambda J_{|x-y|})\), and let
\[
 \theta(\lambda)=\Pp_\lambda(0\leftrightarrow\infty),\qquad \lambda_c=\inf\{\lambda:\theta(\lambda)>0\},\qquad \Phi(N)=\sum_{d\ge1}\min(d,N)J_d .
\]
If \(J_d\) is of order \(d^{-2}\), then \(\theta(\lambda_c)>0\) \cite{AN}. If \(J_d\ge cd^{-s}\) with \(s<2\), then \(\theta(\lambda_c)=0\) \cite{Be}. Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjectured that \(\theta(\lambda_c)=0\) whenever \(d^2J_d\to\infty\). For regular \(J\) this was proved in \cite{P3}. We look at couplings that live on the powers of two, and write
\[
 u_j=2^jJ_{2^j}.
\]
These kernels are sparse. Most couplings vanish, so \(d^2J_d\to\infty\) fails, and one can ask what the right condition on the few couplings is. The answer is the analogue of the conjecture for dyadic scales: \(\sum_{2^j\le d<2^{j+1}}dJ_d\) has to tend to infinity. This follows from \(d^2J_d\to\infty\), and here the sum is \(u_j\).

\begin{theorem}\label{thm:main}
Let \(J_{2^j}>0\) for \(j\ge0\), \(J_d=0\) for all other \(d\), and \(\sum_jJ_{2^j}<\infty\). Suppose that for some \(j_1\) the sequence \(J_{2^j}\) is nonincreasing and \(u_j\) is nondecreasing for \(j\ge j_1\), and that the limits
\[
 q=\lim_{j\to\infty}\frac{J_{2^{j+1}}}{J_{2^j}},\qquad b=\lim_{j\to\infty}\frac{\log(1/J_{2^j})}{\log j}\in[1,\infty]
\]
exist. Then \(0<\lambda_c<\infty\), and \(\theta(\lambda_c)=0\) if and only if \(u_j\to\infty\).
\end{theorem}

Since the sum is finite and the terms are eventually nonincreasing, \(jJ_{2^j}\) is bounded, so \(b\ge1\) if the limit exists. The transition is continuous, for example, if for large \(j\) the coupling \(J_{2^j}\) is one of
\[
 j^{-b}\ (b>1),\qquad \frac1{j\log^2j},\qquad e^{-\kappa j^\gamma}\ (\kappa>0,\ 0<\gamma<1),\qquad 2^{-\sigma j}\ (0<\sigma<1),\qquad 2^{-j}\log\log j .
\]

Some parts of Theorem~\ref{thm:main} are known. If \(u_j\) is bounded, then \(\Phi(N)/\log N\) is bounded, and \(\theta(\lambda_c)>0\) by \cite[Corollary~1.2]{PJ}. If \(q=1\) and \(b<2\), then \(\theta(\lambda_c)=0\) by a theorem of Hutchcroft \cite[Theorem~1.2]{Hu}, which also gives a power law for the cluster size. It asks that for some \(a\in(\frac12,1)\) and \(c>0\) at least \(c\eps^{-a}\) distances \(d\) have \(J_d\ge\eps\), for all small \(\eps\). For \(J_{2^j}=j^{-b}\) one has \(a=1/b\), so \(b=2\) is the first case that is not covered. If \(q<1\) and \(u_j\ge(\log j)^\kappa\) with \(\kappa>18\), then continuity was proved in \cite[Corollary~1.3]{P4} for the sequences listed there. What remained were slowly growing \(u_j\), and the range between \(j^{-2}\) and \(2^{-\eta j}\). These are the subject of the following theorems. The first one allows other couplings as well.

\begin{theorem}\label{thm:slow}
Suppose that there are \(j_0\ge1\), \(A<\infty\), \(\eta\in(0,1)\) and a nondecreasing sequence \(w_j>0\), \(j\ge j_0\), with \(w_j\to\infty\), such that
\begin{enumerate}[label=(\alph*)]
\item \(w_j\le A2^{(1-\eta)(j-i)}w_i\) for \(j\ge i\ge j_0\);
\item \(u_j\ge w_j\) for \(j\ge j_0\);
\item for infinitely many \(k\), with \(h=\lfloor k/2\rfloor\),
\[
 \Phi(2^s)\le Ak\,w_s\quad(h\le s\le k)\qquad\text{and}\qquad\sum_{h<s\le k}\frac{\Phi(2^s)-\Phi(2^{s-1})}{w_s}\le Ak .
\]
\end{enumerate}
Then \(\lambda_c<\infty\), and if \(\theta(\lambda)>0\), then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). In particular \(\theta(\lambda_c)=0\).
\end{theorem}

\begin{corollary}\label{cor:slow}
The conclusions of Theorem~\ref{thm:slow} hold in the following two cases.
\begin{enumerate}[label=(\roman*)]
\item \(J_d=0\) unless \(d\) is a power of two, \(u_j>0\) is nondecreasing for \(j\ge j_1\), \(u_j\to\infty\), and \(J_{2^j}\le A2^{-\eta(j-i)}J_{2^i}\) for \(j\ge i\ge j_1\), with some \(j_1\), \(A\) and \(\eta\in(0,1)\).
\item \(u_j\ge w_j\) for large \(j\) and \(\Phi(2^k)\le Ak\,w_k\) for infinitely many \(k\), where \(w_j>0\) is nondecreasing, \(w_j\to\infty\) and \(w_{2j}\le Aw_j\).
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Let \(w_j=u_j\). Then (a) and (b) are clear. As \(\Phi(2^s)-\Phi(2^{s-1})=2^{s-1}\sum_{j\ge s}J_{2^j}\le Cu_s\), the second part of (c) holds, and \(\Phi(2^s)\le C+C\sum_{i\le s}u_i\le Csu_s\) gives the first.

(ii) We have \(A\ge1\) and \(w_j\le A(j/i)^{\log_2A}w_i\le C2^{(j-i)/2}w_i\) for \(j\ge i\), which is (a) with \(\eta=\frac12\). Let \(\Phi(2^k)\le Akw_k\). For \(h\le s\le k\) then \(\Phi(2^s)\le\Phi(2^k)\le Akw_k\le Ckw_h\), and the sum in (c) is at most \(\Phi(2^k)/w_h\le Ck\).
\end{proof}

Part (ii) contains \cite[Theorem~1.1]{P4}, where \(w_j=\alpha j^a\). It also shows how close to the inverse square the transition is already continuous. Let \(J_d=d^{-2}\), and add \(g(j)2^{-j}\) to \(J_{2^j}\) for every \(j\). If \(g\ge0\) is bounded, the transition is discontinuous by \cite[Corollary~1.2]{PJ}. If \(g>0\) is nondecreasing with \(g(j)\to\infty\) and \(g(2j)\le Ag(j)\), then \(\theta(\lambda_c)=0\), however slowly \(g\) grows.

The next theorem is about slowly decaying couplings. Again other couplings are allowed.

\begin{theorem}\label{thm:heavy}
Suppose that there are \(a,b,c,C>0\) with \(J_{2^j}\ge cj^{-b}\) for all large \(j\) and \(\sum_{d>N}J_d\le C(\log N)^{-a}\) for all \(N\ge2\). Then the conclusions of Theorem~\ref{thm:slow} hold.
\end{theorem}

For \(b<2\) the continuity is contained in Hutchcroft's theorem, without the condition on the sum. (If the pairs with \(J_d>0\) do not connect \(\Z\), apply that theorem to the component of \(0\).) We have not found the case \(b\ge2\) in the literature.

\begin{theorem}\label{thm:middle}
Let \(J_d=0\) unless \(d\) is a power of two, and \(J_{2^j}=e^{-g(j)}\) for \(j\ge0\). Suppose that for some \(j_1\) the sequence \(J_{2^j}\) is nonincreasing and \(u_j\) is nondecreasing for \(j\ge j_1\). The conclusions of Theorem~\ref{thm:slow} hold in each of the following cases.
\begin{enumerate}[label=(\roman*)]
\item \(c_0\sqrt j\le g(j)\le j/3\) for some \(c_0>0\) and all large \(j\).
\item \(g(j)\ge3\log j\) for all large \(j\), and \(\liminf_{j\to\infty}g(j)/\sqrt j=0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the other theorems]
We have \(\lambda_c>0\) since \(\sum_dJ_d<\infty\), and \(\lambda_c<\infty\) by Corollary~\ref{cor:finite} below, since \(u_j\ge u_{j_1}>0\) for \(j\ge j_1\). Let \(J_{2^j}=e^{-g(j)}\). The sequence \(u_j\) is nondecreasing for \(j\ge j_1\), so it is bounded or tends to infinity.

If it is bounded, then \(\Phi(N)/\log N\) is bounded, so \(\theta(\lambda_c)>0\) by \cite[Corollary~1.2]{PJ}. Let \(u_j\to\infty\).
\begin{itemize}
\item If \(q<1\), let \(q<2^{-\eta}<1\). Then \(J_{2^j}\le A2^{-\eta(j-i)}J_{2^i}\) for \(j\ge i\ge j_1\), and Corollary~\ref{cor:slow}(i) applies.
\item If \(q=1\) and \(b<2\), then \(J_{2^j}\ge cj^{-b'}\) with some \(b'\in(1,2)\), and \cite[Theorem~1.2]{Hu} applies.
\item If \(q=1\) and \(2\le b<\infty\), then \(j^{-b-1}\le J_{2^j}\le j^{-b+1/2}\) for large \(j\), so \(\sum_{i>j}J_{2^i}\le Cj^{-1/2}\), and Theorem~\ref{thm:heavy} applies.
\item If \(q=1\) and \(b=\infty\), then \(g(j)/j\to0\), and \(g(j)\ge3\log j\) for large \(j\). Either \(g(j)\ge c_0\sqrt j\) for some \(c_0>0\) and all large \(j\), or \(\liminf_jg(j)/\sqrt j=0\). So Theorem~\ref{thm:middle} applies.\qedhere
\end{itemize}
\end{proof}

\subsection{The ideas}

Suppose that \(\theta(\lambda)>0\). The task is to find an interval \(I\) of length \(N\) in which, with probability close to \(1\), a single cluster contains most of the points of \(I\) that lie in large clusters. This event depends on finitely many pairs, so its probability is still close to \(1\) for some \(\lambda'<\lambda\), and a renormalization at \(\lambda'\) gives \(\theta(\lambda')>0\). The strategy goes back to Berger \cite{Be}.

\emph{Shorter edges.} On the hierarchical lattice two neighbouring blocks of length \(2^j\) are joined only by edges of their own scale, and the coupling between them plays the role of \(u_j\). They fail to be joined with probability about \(e^{-cu_j}\), and this has to be summable. The critical growth is indeed \(\log j\) there \cite[Theorem~1.1]{BH}. On \(\Z\) there are also edges of length \(2^i\), \(i<j\), near the common end of the two blocks. To separate the blocks one has to close edges at all these scales, and this has probability about \(\exp(-c\sum_{i\le j}u_i)\). There are \(2^j\) places at which this can happen, so growth of \(u_j\) beyond a constant is enough. In the renormalization of Section~\ref{sec:renorm} consecutive blocks overlap, so that neighbouring good blocks need no edge between them. A block that is not good is crossed by edges of many lengths. Its own small probability appears as a factor in the recursion, and therefore the probabilities \(e^{-cu_j}\) need not be summable over the scales.

\emph{Digits.} As in \cite{P4}, write the points of a block in binary. A change of one digit moves a point by a power of two, so the points form a cube whose edges are pairs that carry a coupling. Two points \(x,x+2^i\) in different clusters with at least \(M\) points each are rare if \(MJ_{2^i}\) is large. This is the two-ghost inequality of Hutchcroft \cite{Hu}, in the tradition of \cite{AKN}. If the exceptional points and pairs are rare enough, then by isoperimetry one cluster contains most of the cube. On the cube of dimension \(r\) rare enough means density much smaller than \(1/\sqrt r\).

For slowly growing \(u_j\) (Section~\ref{sec:slow}) the exceptional density is \((\log r)/r\) at a good scale, which is found by a maximal inequality.

For \(J_{2^j}=j^{-2}\) no rate for the density of points in clusters of intermediate size is available. Here we compare points that differ in about \(\sqrt r\) digits (Section~\ref{sec:heavy}). By concentration of measure most points of the cube are within this distance of any given set of positive density. The pairs on the way are opened by force. This costs a factor \(J_{2^r}^{-C\sqrt r}\), which is affordable if clusters with \(J_{2^r}^{-C\sqrt r}\) points are still short compared with the block. That is the case if \(\log(1/J_{2^r})\) is much smaller than \(\sqrt r\).

In the remaining range, \(\log(1/J_{2^r})\ge c\sqrt r\), one can again use single digits (Section~\ref{sec:middle}). The clusters whose size lies between about \(1/J_{2^r}\) divided by a power of \(r\) and \(1/J_{2^r}\) times a power of \(r\) are exceptional. These ranges are disjoint for a sequence of scales \(r_i\) that grows at most like \((i\log i)^2\). As \(\sum_i1/(i\log i\,\log\log i)=\infty\), there are scales at which the exceptional density is below \(1/(\sqrt r\log\log r)\). To use such a small gain we need a lemma on random subsets of the cube \(\{0,1\}^m\) that allows us to remove a further set of proportion of order \(1/m\) (Lemma~\ref{lem:sites}). It is applied with \(m\) of order \(\log\log r\).

\subsection{What is left}

We do not treat irregular sequences. For general \(J\) we do not know whether \(\Phi(N)/\log N\to\infty\) implies \(\theta(\lambda_c)=0\). If the limit inferior of this ratio is finite, the transition, if there is one, is discontinuous \cite[Corollary~1.2]{PJ}. A simple kernel to which our results do not apply has \(J_d=2^{-i}\) at \(d=2^{2^i}\), \(i\ge1\), and \(J_d=0\) otherwise. In the range of Theorem~\ref{thm:middle} we have not looked at additional couplings at other distances. The proofs give no rate at which \(\theta(\lambda)\) tends to \(0\) as \(\lambda\downarrow\lambda_c\).

Apart from the known cases named above, we have not found the theorems of this section in the literature.

\section{Inputs}\label{sec:inputs}

\subsection{Conventions}

Logarithms without a base are natural. Constants \(c,C>0\) may change from line to line. A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\); this sum is its \emph{mass}. Let \(G_K\) be the random multigraph on \(\Z\) in which the pairs \(\{x,y\}\) carry independent Poisson numbers of edges with means \(K_{|x-y|}\). Its clusters are those of percolation with probabilities \(1-\exp(-K_{|x-y|})\), so \(\Pp_\lambda\) belongs to \(K=\lambda J\). If \(K=H+\Lambda\), then \(G_K\) is the union of independent graphs with kernels \(H\) and \(\Lambda\). Let \(\cl_x^K\) be the cluster of \(x\) in \(G_K\). For an interval \(I\), a \emph{cluster of} \(I\) is a cluster of the graph induced on \(I\), and ``\(x\leftrightarrow y\) in \(I\)'' is defined in the same way. Two points of \(\{0,1\}^m\) are neighbours if they differ in one digit.

\subsection{Lemmas from an earlier paper}

The following four lemmas are proved in \cite{P4}. The first is \cite[Lemma~2.1]{P2}, the second a version of the two-ghost inequality \cite[Theorem~3.1]{Hu}, and the third is known up to constants, see the references in \cite{P4}.

Let \(q_K(N)\) be the expectation of \(\#\text{edges}-\#\text{vertices}+\#\text{components}\) for the graph induced by \(G_K\) on \([1,N]\).

\begin{lemma}[{\cite[Lemma~2.1]{P4}}]\label{lem:excess}
The limit \(p_K=\lim_Nq_K(N)/N\) exists, and \(c_K(N)=Np_K-q_K(N)\) is nonnegative, nondecreasing in \(N\) and at most \(\sum_d\min(d,N)K_d\). If \(0\le E\le K\), \(H=K-E\) and \(K^v=H+vE\), then
\begin{align*}
 q_K(N)-q_H(N)&=\int_0^1\sum_{1\le i<l\le N}E_{l-i}\,\Pp_{K^v}(i\leftrightarrow l\text{ in }[1,N])\,\dd v,\\
 p_K-p_H&=\int_0^1\sum_dE_d\,\Pp_{K^v}(0\leftrightarrow d)\,\dd v.
\end{align*}
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.2 and (2.2)]{P4}}]\label{lem:ghost}
Let \(K_d>0\), \(p=1-\exp(-K_d)\) and \(M>0\). The probability that \(0\) and \(d\) lie in different clusters of \(G_K\) with at least \(M\) points each is at most \(11(pM)^{-1/2}\). For an interval \(Y\) let \(\cl^Y_x\) be the cluster of \(x\) in the graph induced on \(Y\). Then
\[
 \sum_{x:\,x,x+d\in Y}\Pp_K\bigl(\cl^Y_x\ne\cl^Y_{x+d},\ |\cl^Y_x|\ge M,\ |\cl^Y_{x+d}|\ge M\bigr)\le11|Y|(pM)^{-1/2}.
\]
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.3]{P4}}]\label{lem:harper}
If \(S\subset\{0,1\}^m\) and \(|S|\le2^m/2\), then at least \(\frac{\sqrt3}2|S|/\sqrt m\) points outside \(S\) have a neighbour in \(S\). For every \(S\) at least \(\frac{\sqrt3}2\min(|S|,2^m-|S|)\) edges of the cube join \(S\) to its complement.
\end{lemma}

Let \(Q=2^{j_0}\) with \(J_Q>0\). For a power of two \(L\ge4Q\) and \(n_1>0\) let \(\chi(x)=1\) if the cluster of \(x\) in the graph induced on \([x-L/4,x+L/4]\) has at least \(n_1\) points, and \(\chi(x)=0\) otherwise. Let
\[
 F=\{x\in Q\Z:\chi(x)=1\}.
\]
If \(|x-y|>L/2\), then \(\chi(x)\) and \(\chi(y)\) are independent. If \(\chi(x)=1\), then \(|\cl^K_x|\ge n_1\).

\begin{lemma}[{\cite[Lemma~5.2]{P4}}]\label{lem:local}
\(\Pp_\lambda(\chi(0)=1)\ge\theta(\lambda)-8\lambda n_1\Phi(L)/L\).
\end{lemma}

\subsection{Random sites on the cube}

\begin{lemma}\label{lem:sites}
Let \(p_0,\delta_1\in(0,1)\). There are \(\tau>0\) and \(m_0\) such that for \(m\ge m_0\) the following holds. Let \(F\subset\{0,1\}^m\) contain each point independently with probability \(p\ge p_0\). With probability at least \(1-\exp(-2^{m/2})\) we have \(|F|\ge p_02^m/2\), and for every \(B\subset\{0,1\}^m\) with \(|B|\le\tau2^m/m\) some component of \(F\setminus B\) contains all but at most \(\delta_12^m\) points of \(F\).
\end{lemma}

The set \(B\) may depend on \(F\). A set of proportion of order \(1/m\) cannot cut the cube into two large pieces, because about \(2^m\) edges have to be destroyed for this, and a point has only \(m\) edges. In \cite[Lemma~3.1]{P4} only \(|B|\le2^mm^{-4}\) was allowed, and the exceptional probability was \(Ce^{-cm}\).

\begin{proof}
Write \(v+e_i\) for \(v\) with digit \(i\) changed. Let \(\beta=p_0^3/6\) and \(\gamma=p_0^2/16\). Call \(v\) \emph{typical} if
\begin{enumerate}[label=(t\arabic*)]
\item \(v\) has at least \(p_0m/2\) neighbours in \(F\);
\item for every \(i\) at least \(p_0^2m/2\) indices \(j\ne i\) have \(v+e_j\in F\) and \(v+e_i+e_j\in F\);
\item for all \(a\ne b\) at least \(p_0^3m/2\) indices \(j\notin\{a,b\}\) have \(v+e_j,\ v+e_a+e_j,\ v+e_b+e_j\in F\).
\end{enumerate}
For given \(i\), or \(a,b\), the events for different \(j\) are independent. So by Chernoff's bound \(v\) is not typical with probability at most \(e^{-c'm}\) for large \(m\), and we may take \(c'\le\frac1{10}\). The number \(R_0\) of points that are not typical changes by at most \(2m^2\) if one site is changed. By McDiarmid's inequality \cite{McD}, \(R_0\le2\cdot2^me^{-c'm}\) outside an event of probability at most \(\exp(-2^me^{-2c'm}/(2m^4))\le\exp(-2\cdot2^{m/2})\) for large \(m\). Moreover \(|F|\ge p_02^m/2\) outside an event of probability at most \(\exp(-c2^m)\). For large \(m\) the two exceptional events together have probability at most \(\exp(-2^{m/2})\). The rest of the argument is deterministic. We may assume that \(\delta_1\le p_0/4\).

Let \(|B|\le\tau2^m/m\), and suppose that no component of \(F\setminus B\) contains all but \(\delta_12^m\) points of \(F\). Then \(|B|\le(\delta_1/2)2^m\) for small \(\tau\), and \(F\setminus B\) is the union of two disjoint sets \(S,S'\) with at least \((\delta_1/6)2^m\) points each, such that no edge of the cube joins \(S\) and \(S'\). Indeed, if some component has at least \((\delta_1/6)2^m\) points, take it as \(S\). Otherwise collect components until there are at least \((\delta_1/6)2^m\) points; there are then at most \((\delta_1/3)2^m\).

Let \(H\) be the set of points with at least \(\beta m\) neighbours in \(B\). Then \(|H|\le|B|/\beta\). Let \(v\notin H\) be typical, \(w=v+e_a\in S\) and \(w'=v+e_b\in S'\). For each \(j\) as in (t3) the points
\[
 w,\quad w+e_j,\quad v+e_j,\quad w'+e_j,\quad w'
\]
form a path in \(F\), so one of its three inner points is in \(B\). These inner points are neighbours of \(w\), \(v\) and \(w'\), respectively. So one of \(w,v,w'\) has at least \(p_0^3m/6=\beta m\) neighbours in \(B\), and \(w\in H\) or \(w'\in H\). It follows that all neighbours of \(v\) in \(S\), or all its neighbours in \(S'\), belong to \(H\). Let \(s(v),s'(v),h(v)\) be the numbers of neighbours of \(v\) in \(S,S',H\). Then
\begin{equation}\label{eq:minority}
 \min(s(v),s'(v))\le h(v)\qquad\text{for all typical }v\notin H.
\end{equation}

Let \(Z\) be the set of all \(v\) that are not typical, or in \(H\), or have \(h(v)\ge\gamma m\). Since \(\sum_vh(v)=m|H|\),
\[
 |Z|\le R_0+(1+1/\gamma)|B|/\beta\le C_5\tau2^m/m
\]
for large \(m\), depending on \(\tau\), where \(C_5\) depends on \(p_0\) only. Let \(v\notin Z\). Then \(s(v)+s'(v)\ge(p_0/2-\beta)m\ge p_0m/3\), and the smaller of the two numbers is at most \(\gamma m\le p_0m/16\). Let \(f(v)=S\) if \(s(v)>s'(v)\), and \(f(v)=S'\) otherwise. If \(v\in S\setminus Z\), then \(v\) has no neighbour in \(S'\), so \(f(v)=S\). The same holds for \(S'\).

Let \(v\) and \(v'=v+e_i\) be outside \(Z\) with \(f(v)=S\), \(f(v')=S'\). Of the at least \(p_0^2m/2\) indices \(j\) in (t2) at most \(2\beta m\) have \(v+e_j\in B\) or \(v'+e_j\in B\), and at most \(2\gamma m\) have \(v+e_j\in S'\) or \(v'+e_j\in S\). As \(2\beta+2\gamma\le p_0^2(\frac13+\frac18)<p_0^2/2\), there is \(j\) with \(v+e_j\in S\) and \(v'+e_j\in S'\). These two points are neighbours, a contradiction. So all edges that leave \(X=\{v\notin Z:f(v)=S\}\) end in \(Z\), and there are at most \(m|Z|\le C_5\tau2^m\) of them. But \(X\) contains \(S\setminus Z\), and its complement contains \(S'\setminus Z\). Both have at least \((\delta_1/7)2^m\) points for large \(m\), and by Lemma~\ref{lem:harper} at least \(\frac{\sqrt3}{14}\delta_12^m\) edges leave \(X\). This is a contradiction if \(\tau\) is small, depending on \(p_0\) and \(\delta_1\).
\end{proof}

\section{Renormalization with overlapping blocks}\label{sec:renorm}

For an interval \(A\) let
\[
 F(A)=\{x\in A\cap Q\Z:\chi(x)=1,\ [x-L/4,x+L/4]\subset A\}\subset F\cap A .
\]
This set depends only on edges inside \(A\) of length at most \(L/2\).

\begin{lemma}\label{lem:renorm}
Let \(\lambda_0>0\), \(0<\theta_0\le1\), and let \(Q\) be a power of two. There are \(W_0,R_0<\infty\) and \(\eps_0>0\), depending only on \(\lambda_0,\theta_0,Q\), such that the following holds. Let \(\lambda'\ge\lambda_0\), \(N=2^s\), let \(L\) be a power of two with \(4Q\le L\le N/R_0\), let \(n_1>0\), and suppose that
\begin{enumerate}[label=(\alph*)]
\item \(2^jJ_{2^j}\ge W_0\) for all \(j\ge s\);
\item \(\vartheta_1:=\Pp_{\lambda'}(\chi(0)=1)\ge\theta_0\);
\item \(\Pp_{\lambda'}\bigl(\text{some cluster }T\text{ of }I=(0,N]\text{ satisfies }|F(I)\setminus T|\le\eps_0N/Q\bigr)\ge1-\eps_0\).
\end{enumerate}
Then \(\theta(\lambda')>0\). Here \(W_0\) can be any number with \(\lambda_0W_0\ge256Q/(3\theta_0^2)\), and then \(R_0\) and \(\eps_0\) depend only on \(\theta_0\) and \(Q\).
\end{lemma}

\begin{proof}
Everything refers to \(\Pp_{\lambda'}\). Let \(r_n=r_0+n\) with an integer \(r_0\ge10\) fixed below, \(h_0=N/2\) and \(h_{n+1}=2^{r_n}h_n\). A \emph{half-block of level} \(n\) is an interval \((ah_n,(a+1)h_n]\), and a \emph{block of level} \(n\) is \((ah_n,(a+2)h_n]\), \(a\in\Z\). So consecutive blocks overlap in a half-block. Let \(\eps^{(0)}=2\eps_0\) and
\[
 \eps^{(n+1)}=\eps^{(n)}+L/h_n+2\cdot2^{-r_n/2}.
\]
We choose \(r_0\) with \(\sum_n2\cdot2^{-r_n/2}\le\theta_0^2/64\), and later \(\eps_0,R_0\) such that \(\eps^{(n)}+L/h_n\le\theta_0^2/16\) for all \(n\). A block \(B\) of level \(n\) is \emph{good} if
\begin{enumerate}[label=(G\arabic*)]
\item some cluster \(T\) of the graph induced on \(B\) satisfies \(|(F(B)\cap Y)\setminus T|\le\eps^{(n)}h_n/Q\) for both halves \(Y\) of \(B\); let \(T(B)\) be such a cluster, chosen by a fixed rule;
\item \(|F(Y)|\ge\vartheta_1h_n/(2Q)\) for both halves \(Y\) of \(B\).
\end{enumerate}
Let \(p_n\) be the probability that a block of level \(n\) is not good.

\emph{Overlapping good blocks.} Let \(B,B'\) be good and consecutive, with common half \(Y\). Then \(F(Y)\subset F(B)\cap F(B')\cap Y\) has at least \(\theta_0h_n/(2Q)\) points, and \(T(B)\) and \(T(B')\) miss at most \(\theta_0^2h_n/(16Q)\) of them each. So \(T(B)\cap T(B')\ne\emptyset\).

\emph{One step.} Let \(r=r_n\), \(h=h_n\), and let \(B\) be a block of level \(n+1\). It consists of half-blocks \(H_1,\dots,H_{2\cdot2^r}\) of level \(n\), and it contains the blocks \(B_i=H_i\cup H_{i+1}\). If \(|i-i'|\ge2\), then \(B_i\) and \(B_{i'}\) are disjoint, and the events that they are good are independent. With probability at most \(2\cdot4^rp_n^2\) two disjoint \(B_i\) are not good. Exclude this. Then all \(B_i\) are good, or the indices of those that are not good are in \(\{i_*,i^*\}\) with \(i^*\in\{i_*,i_*+1\}\).

Let some consecutive \(B_i\) be good. The union \(T\) of their clusters \(T(B_i)\) is connected. Let \(H_j\) be one of the half-blocks that they cover. A point of \(F(B)\cap H_j\) is within distance \(L/4\) of an end of \(H_j\), or it belongs to \(F(B_i)\cap H_j\) for one of these blocks. So \(T\) misses at most \(\eps'h/Q\) points of \(F(B)\cap H_j\), where \(\eps'=\eps^{(n)}+L/h\).

If all \(B_i\) are good, then (G1) holds for \(B\). Otherwise let the left region be \(H_1\cup\dots\cup H_{i_*}\) if \(i_*\ge2\), and empty if \(i_*=1\). Let the right region be \(H_{i^*+1}\cup\dots\cup H_{2\cdot2^r}\) if this has at least two half-blocks, and empty otherwise. Each region is covered by good blocks \(B_i\) inside it. Let \(T_-,T_+\) be the unions of their clusters. At most one half-block lies between two nonempty regions.

Suppose first that one of the regions has fewer than \(2^{r/2}\) half-blocks. Drop it. The points that are not covered lie in at most \(2^{r/2}+1\) half-blocks at one end of \(B\), all in the same half of \(B\). So the other region gives (G1) for \(B\), since \(\eps'+(2^{r/2}+1)2^{-r}\le\eps^{(n+1)}\).

Suppose now that both regions have at least \(2^{r/2}\) half-blocks. If \(T_-\) and \(T_+\) are joined in \(B\), then (G1) holds for \(B\), since \(\eps'+2^{-r}\le\eps^{(n+1)}\). Let the left region be \((g_0,g_-]\) and the right one \((g_+,g_1]\), \(g_+-g_-\in\{0,h\}\). For \(2\le i\le\lfloor r/2\rfloor\) let \(2^j=2^ih\) and \(A_i=(g_+-2^j,g_-]\). This is a union of half-blocks in the left region, \(A_i+2^j=(g_+,g_-+2^j]\) is a union of half-blocks in the right region, and \(|A_i|\ge\frac34 2^j\). Consider the points \(x\in A_i\cap Q\Z\) with \([x-L/4,x+L/4]\subset A_i\) and \(\chi(x)=\chi(x+2^j)=1\). The two factors are independent, so the mean number of these points is at least \(\vartheta_1^2(|A_i|-L)/Q\). Cut \(A_i\) into intervals of length \(L\). The numbers from every second interval are independent and at most \(L/Q\) each. If \(R_0\ge8\), then \(|A_i|\ge4L\), and by Hoeffding's inequality the number of these points is at least \(\vartheta_1^2|A_i|/(2Q)\), outside an event of probability at most \(4\exp(-c\theta_0^4h/L)\). The set \(T_-\) misses at most \(\eps'|A_i|/Q\) of the points \(x\), and \(T_+\) misses at most \(\eps'|A_i|/Q\) of the points \(x+2^j\). As \(\eps'\le\vartheta_1^2/16\), at least \(\vartheta_1^2|A_i|/(4Q)\) of the \(x\) have \(x\in T_-\) and \(x+2^j\in T_+\). By (a) and \(2^j\ge4h_0\ge N\), the mean number of edges of length \(2^j\) between \(T_-\) and \(T_+\) is at least
\[
 \lambda'J_{2^j}\,\frac{\vartheta_1^2|A_i|}{4Q}\ge c_1W_0,\qquad c_1=\frac{3\lambda_0\theta_0^2}{16Q}.
\]
The events that the \(B_i\) are good, the sets \(T_\pm\) and the numbers of points above are determined by the edges shorter than \(2h\). The edges of the lengths \(2^ih\), \(i\ge2\), are independent of them. So, given the shorter edges, \(T_-\) and \(T_+\) are not joined with probability at most
\[
 q=\exp\bigl(-c_1W_0(\lfloor r/2\rfloor-1)\bigr)\le\exp(-c_1W_0r/4).
\]
This uses edges of all lengths between \(4h_n\) and \(2^{r/2}h_n\) near the gap.

Condition (G2) for \(B\) fails with probability at most \(4\exp(-c\theta_0^2h_{n+1}/L)\), again by Hoeffding's inequality. There are at most \(4\cdot2^r\) possible positions \((i_*,i^*)\). For each of them and each \(i\le r/2\) we exclude the event that the number of points is too small. Altogether
\begin{equation}\label{eq:rec}
 p_{n+1}\le2\cdot4^rp_n^2+2\cdot2^rp_nq+e_n,\qquad e_n=Cr2^r\exp(-c\theta_0^4h_n/L).
\end{equation}
The second term is the probability that some \(B_i\) is not good and, given the shorter edges, the two sets are not joined.

\emph{Induction.} Let \(c_1W_0\ge16\). Then \(q\le e^{-4r_n}\le2^{-4r_n}\). We claim that \(p_n\le2^{-4r_n}\). If this holds for \(n\), then with \(r=r_n\)
\[
 p_{n+1}\le2^{1-6r}+2^{1-7r}+e_n\le\tfrac12 2^{-4(r+1)}+e_n .
\]
As \(h_n/L\ge2^{r_0n}R_0/2\), we have \(e_n\le\frac12 2^{-4(r_n+1)}\) for all \(n\) if \(R_0\) is large, depending on \(\theta_0\) and \(r_0\). For \(n=0\), (G1) holds for \(I\) with probability at least \(1-\eps_0\) by (c), since \(\eps_0N/Q=2\eps_0h_0/Q\), and (G2) fails with probability at most \(4\exp(-c\theta_0^2R_0)\). So \(p_0\le2^{-4r_0}\) if \(\eps_0\le2^{-4r_0-1}\) and \(R_0\) is large. Finally \(\eps^{(n)}+L/h_n\le2\eps_0+4L/h_0+\theta_0^2/64\le\theta_0^2/16\) if \(\eps_0\le\theta_0^2/128\) and \(R_0\) is large.

\emph{Conclusion.} A block of level \(n\) is good with probability at least \(\frac12\). Then it has a cluster with at least \((\theta_0/2-\theta_0^2/16)h_n/Q\ge\rho h_n\) points, \(\rho=\theta_0/(4Q)\). So the mean number of \(x\) in the block with \(|\cl_x|\ge\rho h_n\) is at least \(\rho h_n/2\), and \(\Pp(|\cl_0|\ge\rho h_n)\ge\rho/4\) for every \(n\). Hence \(\theta(\lambda')\ge\rho/4>0\).
\end{proof}

\begin{corollary}\label{cor:finite}
If \(\liminf_j2^jJ_{2^j}>0\), then \(\lambda_c<\infty\).
\end{corollary}

\begin{proof}
Let \(2^jJ_{2^j}\ge W>0\) for \(j\ge j_0\) and \(Q=2^{j_0}\). Use Lemma~\ref{lem:renorm} with \(\theta_0=1\), \(W_0=W\) and \(\lambda_0=256Q/(3W)\). Let \(n_1=1\), so that \(\chi=1\) everywhere, let \(L=4Q\), and let \(2^s\ge4QR_0\). As \(\lambda'\to\infty\), the probability that all pairs \(\{x,x+Q\}\subset I\) are open tends to \(1\), and then all points of \(I\cap Q\Z\) are in one cluster of \(I\). So (c) holds for large \(\lambda'\), and \(\theta(\lambda')>0\).
\end{proof}

If \(\Phi(N)/\log N\to\infty\), then \(\lambda_c<\infty\) is also contained in a criterion of Wang, Li, Chen and Yao \cite[Supplement, (S47)]{WLCY}.

\begin{proposition}\label{prop:criterion}
Let \(\theta(\lambda)>0\), and let \(Q\) be a power of two with \(J_Q>0\). There are \(W_0,R_0<\infty\) and \(\eps\in(0,1)\), depending on \(\lambda,\theta(\lambda)\) and \(Q\), such that the following holds. Suppose that for some \(s\), \(N=2^s\), some power of two \(L\) with \(4Q\le L\le N/R_0\) and some \(n_1>0\)
\begin{enumerate}[label=(\alph*)]
\item \(2^jJ_{2^j}\ge W_0\) for all \(j\ge s\);
\item \(\Pp_\lambda(\chi(0)=1)\ge\theta(\lambda)/2\);
\item with \(I=(0,N]\)
\begin{equation}\label{eq:one}
 \Pp_\lambda\bigl(\text{some cluster }T\text{ of }I\text{ satisfies }|(F\cap I)\setminus T|\le\eps N/Q\bigr)\ge1-\eps.
\end{equation}
\end{enumerate}
Then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\).
\end{proposition}

\begin{proof}
Take the constants of Lemma~\ref{lem:renorm} for \(\lambda_0=\lambda/2\), \(\theta_0=\theta(\lambda)/4\), and \(\eps=\eps_0/2\). The event in \eqref{eq:one} and the event \(\chi(0)=1\) depend on finitely many pairs, so their probabilities are continuous in \(\lambda\). As \(F(I)\subset F\cap I\), the conditions of the lemma hold for some \(\lambda'\in(\lambda/2,\lambda)\).
\end{proof}

\section{Slowly growing \texorpdfstring{\(u_j\)}{u\_j}}\label{sec:slow}

In this section we prove Theorem~\ref{thm:slow}. The part \(\lambda_c<\infty\) follows from Corollary~\ref{cor:finite}. By Proposition~\ref{prop:criterion}, and since \(w_j\to\infty\), it is enough to show the following.

\begin{proposition}\label{prop:slow}
Suppose that the hypotheses of Theorem~\ref{thm:slow} hold, and let \(\theta=\theta(\lambda)>0\) and \(Q=2^{j_0}\). For every \(\eps\in(0,1)\) and \(R_0<\infty\) there are arbitrarily large \(s\), a power of two \(L\) with \(4Q\le L\le2^s/R_0\) and \(n_1>0\) such that \(\Pp_\lambda(\chi(0)=1)\ge\theta/2\) and \eqref{eq:one} holds.
\end{proposition}

Let \(K=\lambda J\). Fix \(\delta=\min(2^{-14}\theta^2,\eps/40)\), and let \(\tau\) be the constant of Lemma~\ref{lem:sites} for \(p_0=\theta/2\) and \(\delta_1=\delta\). Then fix a large integer \(i_1\), depending on \(\delta\), and finally let \(k\to\infty\) along the sequence in (c). Constants \(c,C\) depend on \(\lambda,J,A,\eta,\theta\) and \(j_0\), but not on \(\delta,i_1,k,s\). A dependence on \(\delta\) is written as \(C_\delta\). How large \(k\) has to be may depend on \(\delta\) and \(i_1\).

\subsection{A good scale}

Let \(a_s=c_K(2^s)\) and \(\delta_s=(a_s-a_{s-1})/w_s\ge0\). Since \(a_s\le\lambda\Phi(2^s)\) and \(1/w_s\) is nonincreasing, summation by parts, applied twice, gives
\begin{align*}
 \sum_{h<s\le k}\delta_s&\le\frac{a_k}{w_k}+\sum_{h<s<k}a_s\Bigl(\frac1{w_s}-\frac1{w_{s+1}}\Bigr)\\
 &\le\lambda\Bigl[\frac{\Phi(2^h)}{w_{h+1}}+\sum_{h<s\le k}\frac{\Phi(2^s)-\Phi(2^{s-1})}{w_s}\Bigr]\le2\lambda Ak .
\end{align*}
Let \(A_1=32\lambda A\). Call \(s\in(h,k]\) bad if \(\sum_{s-t<s'\le s}\delta_{s'}>A_1t\) for some \(t\) with \(1\le t\le s-h\). Take the largest bad \(s\) with such an interval \((s-t,s]\), then the largest bad \(s\) that is not in it, and so on. These intervals are disjoint and cover all bad \(s\), so there are at most \(2\lambda Ak/A_1=k/16\) bad \(s\). If \(s\) is not bad, then, as \(w\) is nondecreasing,
\begin{equation}\label{eq:maximal}
 c_K(2^s)-c_K(2^{s-t})\le A_1t\,w_s\qquad(1\le t\le s-h).
\end{equation}

For \(s\in(3k/4,k]\) let \(N=2^s\), \(W=w_s\), \(\nu=N/W\), and
\begin{gather*}
 I_2=\Bigl\lceil\frac{30}\eta\log_2k\Bigr\rceil,\qquad m=\lceil2\log_2k\rceil,\qquad D=2^{s-i_1},\qquad D_0=2^{s-I_2},\\
 l=s-I_2-m,\qquad L=2^l,\qquad n_1=\frac L{k^2w_l}.
\end{gather*}
By (a), \(2^{s'}/w_{s'}\ge A^{-1}2^{\eta(s'-s)}2^s/w_s\) for \(s'\ge s\). So \(n_1\) as a function of \(s\) satisfies \(n_1(s')\ge A^{-1}2^{\eta(s'-s)}n_1(s)\), and \(1\le n_1\le\nu\le k^Cn_1\) for large \(k\). If a number lies in \([n_1,\nu)\) both for \(s\) and for \(s'>s\), then \(A^{-1}2^{\eta(s'-s)}\le k^C\). So every number lies in these intervals for at most \(C\log k\) values of \(s\). Hence
\begin{equation}\label{eq:gap}
 \Pp_\lambda(n_1\le|\cl_0|<\nu)\le C(\log k)/k
\end{equation}
for all but \(k/16\) of the \(s\in(3k/4,k]\), with a suitable \(C\). So for large \(k\) there is \(s\in(3k/4,k]\) with \eqref{eq:maximal} and \eqref{eq:gap}. We fix it. By Lemma~\ref{lem:local} and (c), as \(h\le l\le k\),
\[
 \vartheta:=\Pp_\lambda(\chi(0)=1)\ge\theta-8\lambda n_1Akw_l/L=\theta-8\lambda A/k\ge\theta/2 .
\]
Call \(x\) \emph{defective} if \(\chi(x)=1\) and \(|\cl^K_x|<\nu\). Then \(|\cl_x^K|\ge n_1\), so \(x\) is defective with probability at most \(C(\log k)/k\).

\subsection{One distance}

Let \(\Lambda\) be the kernel with \(\Lambda_{2^{s-i}}=\lambda w_{s-i}2^{-(s-i)}\) for \(1\le i\le i_1\), and \(0\) elsewhere. Then \(\Lambda\le K\), and its mass is at most \(\lambda W\sum_{i\le i_1}2^i/N\le\lambda2^{i_1+1}/\nu\). Let
\[
 \eta_0=2^{-i_1},\qquad H=K-\tfrac12\eta_0\Lambda,
\]
and realize \(G_K=G_H\cup G'\), where \(G'\) is independent of \(G_H\) and has the kernel \(\frac12\eta_0\Lambda\). We call \(G'\) the reserved layer. For large \(k\) its edges are longer than \(L\), so \(\chi\) is determined by \(G_H\).

For \(d=2^{s-i}\), \(i_1<i\le s-j_0\), let \(N\beta(d)\) be the mean number of \(x\) with \(1\le x<x+d\le N\) and \(\chi(x)=\chi(x+d)=1\), such that \(x\) and \(x+d\) are not defective and are not connected in \(I\) in the graph \(G_H\).

\begin{lemma}\label{lem:distance}
With \(\iota=\min(i,I_2)\) we have \(\beta(2^{s-i})\le C\iota2^{-\eta\iota/4}\).
\end{lemma}

\begin{proof}
By (a) and (b), \(K_d\ge\lambda w_{s-i}2^{i-s}\ge(\lambda/A)2^{\eta i}/\nu\). Let \(c_3=\min(1,\lambda/(2A))\) and
\[
 y=c_32^{\eta\iota/4},\qquad U=y/\nu\le K_d/2,\qquad\mu=2^{-\eta\iota/2},\qquad M=\mu\nu\le\nu,\qquad n=2^{-\iota}N .
\]
For large \(k\), \(\iota\le I_2\le s-h\). Let \(E\) be the kernel with \(E_d=U\), plus \(\eta_0\Lambda\). The two parts have disjoint supports, \(E\le\frac12K\), and the mass of \(E\) is at most \((y+2\lambda)/\nu\). Let \(K^v=K-(1-v)E\), \(0\le v\le1\), \(H'=K-E\), and
\[
 \Delta=p_K-p_{H'}\le\frac{y+2\lambda}\nu,\qquad f(n')=q_K(n')-q_{H'}(n')=n'\Delta-c_K(n')+c_{H'}(n')\ge0 .
\]
Since \(c_{H'}\) is nondecreasing,
\[
 f(N)\ge f(N)-f(n)\ge(N-n)\Delta-[c_K(N)-c_K(n)] .
\]
By the two formulas of Lemma~\ref{lem:excess}, in which all terms are nonnegative, and by \eqref{eq:maximal},
\begin{align*}
 \int_0^1U\sum_{x=1}^{N-d}\Pp_{K^v}(x\leftrightarrow x+d,\text{ but not in }I)\,\dd v&\le N\Delta-f(N)\le n\Delta+c_K(N)-c_K(n)\\
 &\le2^{-\iota}W(y+2\lambda)+A_1\iota W .
\end{align*}
So for some \(v\in[0,\frac12]\) the sum over \(x\) is at most \(2/U\) times the right side. As \(NU=yW\),
\begin{equation}\label{eq:outside}
 \frac1N\sum_{x=1}^{N-d}\Pp_{K^v}(x\leftrightarrow x+d,\text{ but not in }I)\le\frac{2[2^{-\iota}(y+2\lambda)+A_1\iota]}y\le C\iota2^{-\eta\iota/4}.
\end{equation}
Fix this \(v\). As \(v\le\frac12\), \(K^v\le K-\frac12E\le H\le K\). So we may assume \(G_{K^v}\subset G_H\subset G_K\), where \(G_K\) is the union of \(G_{K^v}\) and an independent graph with kernel \((1-v)E\). Let \(x\) be counted in \(\beta(d)\). Then \(|\cl^K_x|,|\cl^K_{x+d}|\ge\nu\ge M\), and one of the following holds.
\begin{itemize}
\item One of the clusters of \(x\) and \(x+d\) in \(G_{K^v}\) has fewer than \(M\) points. Then an edge of the independent graph has an end in it. This has probability at most \(4M(y+2\lambda)/\nu=4\mu(y+2\lambda)\le C2^{-\eta\iota/4}\).
\item Both clusters in \(G_{K^v}\) have at least \(M\) points, and they are different. By Lemma~\ref{lem:ghost} and \(K^v_d\ge K_d/2\) this has probability at most \(C(K_dM)^{-1/2}\le C(2^{\eta i}\mu)^{-1/2}\le C2^{-\eta\iota/4}\). Here we used that \(K_d\) is bounded.
\item \(x\) and \(x+d\) are connected in \(G_{K^v}\), but not in \(I\). For this we have \eqref{eq:outside}.\qedhere
\end{itemize}
\end{proof}

So \(\beta(d)\le k^{-4}\) for \(Q\le d<D_0\) and large \(k\), and
\begin{equation}\label{eq:sumbeta}
 \sum_{i_1<i\le I_2}\beta(2^{s-i})\le C2^{-\eta i_1/5}.
\end{equation}

\subsection{Blocks of length \texorpdfstring{\(D_0\)}{D0}}

In this and the next subsection, connections in \(I\) refer to the graph \(G_H\). Cut \(I\) into intervals \(V'\) of length \(D_0\), and write
\[
 V'\cap Q\Z=\{x_0+Qu+Lz:0\le u<2^\ell,\ 0\le z<2^m\},\qquad 2^\ell=L/Q .
\]
Read \(u\) and \(z\) in binary. A change of one digit changes the point by a power of two in \([Q,D_0)\). For given \(u\) let \(F_u=\{z:\chi(x_0+Qu+Lz)=1\}\). Its points are present independently with probability \(\vartheta\). Let \(B_u\) be the set of all \(z\in F_u\) whose point is defective, or for which some \(z'\in F_u\) differs from \(z\) in one digit, neither point is defective, and the two points are not connected in \(I\). The mean of \(|B_u|/2^m\), averaged over \(u\) and \(V'\), is at most \(C(\log k)/k+2Qmk^{-4}\le C(\log k)/k\).

Call \(u\) \emph{good} if \(F_u\) has the property in Lemma~\ref{lem:sites} and \(|B_u|\le\tau2^m/m\). The mean proportion of \(u\) that are not good is at most
\[
 \exp(-2^{m/2})+C\frac m\tau\cdot\frac{\log k}k\le C_\delta\frac{(\log k)^2}k .
\]
For good \(u\) consider the component of \(F_u\setminus B_u\) in Lemma~\ref{lem:sites}. It is not empty, since \(\delta<\theta/4\). Its points are not defective, and two neighbours in it are connected in \(I\). So they all lie in one cluster \(T_u\) of \(I\), which contains the points of all but \(\delta2^m\) elements of \(F_u\). The cluster in \(G_K\) that contains \(T_u\) has at least \(\nu\) points. Hence no \(x\in T_u\) with \(\chi(x)=1\) is defective.

Let \(u,u'\) be good and different in digit \(i\) only, with \(T_u\ne T_{u'}\). By Harris' inequality the product \(\chi(x_0+Qu+Lz)\chi(x_0+Qu'+Lz)\) has mean at least \(\vartheta^2\), and these products are independent for even \(z\). So outside an event of probability \(\exp(-c2^m)\) at least \(\vartheta^22^m/4\) values of \(z\) have both factors \(1\), and at least \((\vartheta^2/4-2\delta)2^m\ge\vartheta^22^m/8\) of them give points in \(T_u\) and \(T_{u'}\). These pairs are counted in \(\beta(Q2^i)\). So the mean number of such \((u,i)\), divided by \(2^\ell\) and averaged over \(V'\), is at most \(C\sum_{i<\ell}\beta(Q2^i)+\ell\exp(-c2^m)\le k^{-2}\).

If no cluster of \(I\) is \(T_u\) for at least \((1-3\delta)2^\ell\) of the \(u\), then more than \(\delta2^\ell\) of the \(u\) are not good, or the good \(u\) split into two sets with at least \(\delta2^\ell\) elements each, such that \(T_u\ne T_{u'}\) for \(u,u'\) in different sets. In the second case, by Lemma~\ref{lem:harper}, the smaller set has at least \(c_\delta2^\ell/\sqrt\ell\) neighbours outside, \(c_\delta=\frac{\sqrt3}2\delta\), and each of them is not good or gives a pair \((u,i)\) as above. By Markov's inequality and \(\ell\le k\) all this has probability at most \(C_\delta\sqrt k\,((\log k)^2/k+k^{-2})\le k^{-1/3}\), on average over \(V'\).

So, on average over \(V'\), with probability at least \(1-k^{-1/3}\) there is a cluster \(T(V')\) of \(I\) that is \(T_u\) for at least \((1-3\delta)2^\ell\) of the \(u\). It is unique, since \(3\delta<\frac12\). Then we call \(V'\) \emph{good}, and we have
\begin{equation}\label{eq:shortblock}
 |(F\cap V')\setminus T(V')|\le4\delta D_0/Q,\qquad\text{and no }x\in T(V')\text{ with }\chi(x)=1\text{ is defective}.
\end{equation}

\subsection{Blocks of length \texorpdfstring{\(D\)}{D}}

Let \(V\) be one of the \(2^{i_1}\) blocks of length \(D\) in \(I\), with sub-blocks \(V'_v\), \(v\in\{0,1\}^{m'}\), \(2^{m'}=D/D_0\), \(m'=I_2-i_1\). Write \(T(v)=T(V'_v)\). Suppose that \(v,v'\) are good and differ in digit \(i\) only, and that \(T(v)\ne T(v')\). Let \(d=D_02^i\). The number of points \(x\in V'_v\cap Q\Z\) with \(\chi(x)=\chi(x+d)=1\) has mean \(\vartheta^2D_0/Q\), and by Chebyshev's inequality it is at least half of this outside an event of probability at most \(CL/D_0\le C/k\). By \eqref{eq:shortblock} at least \(\vartheta^2D_0/(4Q)\) of these points have \(x\in T(v)\) and \(x+d\in T(v')\), and they are counted in \(\beta(d)\). So the probability of this event, averaged over \(v\) and \(V\), is at most \(C(\beta(d)+1/k)\).

Let \(v,v'\) be independent and uniform on the cube, and let \(v_i\) have the first \(i\) digits of \(v'\) and the other digits of \(v\). Each \(v_i\) is uniform, and \(v_i,v_{i+1}\) are equal or differ in one digit. So, averaged over \(V\), by \eqref{eq:sumbeta}
\[
 \Pp\bigl(v\text{ or }v'\text{ is not good, or }T(v)\ne T(v')\bigr)\le(m'+1)k^{-1/3}+C\sum_{i_1<i\le I_2}\Bigl(\beta(2^{s-i})+\frac1k\Bigr)\le C2^{-\eta i_1/5}=:\eps_1^2
\]
for large \(k\). In this way no factor \(\sqrt{m'}\) is lost. On average over \(V\), with probability at least \(1-\eps_1\) the proportion of pairs \((v,v')\) that are good with \(T(v)=T(v')\) is at least \(1-\eps_1\). If \(f_T\) is the proportion of those \(v\in\{0,1\}^{m'}\) that are good and have \(T(v)=T\), then \(\sum_Tf_T\le1\), and so \(\max_Tf_T\ge\sum_Tf_T^2\ge1-\eps_1\). So if \(\eps_1\le\delta\), there is a cluster \(T(V)\) of \(I\) in \(G_H\) with
\begin{equation}\label{eq:longblock}
 |(F\cap V)\setminus T(V)|\le5\delta D/Q .
\end{equation}
We call \(V\) good if there is such a cluster, and choose \(T(V)\) by a fixed rule. This depends on \(G_H\) only.

\subsection{The reserved layer}

Index the blocks \(V\subset I\) of length \(D\) by \(\{0,1\}^{i_1}\). The mean proportion of blocks that are not good is at most \(\eps_1\), so the proportion is at most \(\sqrt{\eps_1}\) outside an event of probability \(\sqrt{\eps_1}\).

Let \(V\) and \(V+d\) be good and differ in one digit, \(d=2^{s-i}\), \(1\le i\le i_1\). As before, outside an event of probability at most \(CL/D\) at least \(\vartheta^2D/(2Q)-10\delta D/Q\ge\vartheta^2D/(4Q)\) of the \(x\in V\cap Q\Z\) have \(x\in T(V)\) and \(x+d\in T(V+d)\). Given \(G_H\), the number of edges of \(G'\) of length \(d\) between \(T(V)\) and \(T(V+d)\) is Poisson with mean at least
\[
 \tfrac12\eta_0\lambda w_{s-i}2^{i-s}\cdot\frac{\vartheta^22^{s-i_1}}{4Q}\ge c2^{-2i_1}w_{s-i_1} .
\]
This tends to infinity as \(k\to\infty\) with \(i_1\) fixed. Apart from condition (a) of Proposition~\ref{prop:criterion}, this is the only place in this section where \(w_j\to\infty\) is used. So with probability \(1-o(1)\) all pairs of good neighbours in \(\{0,1\}^{i_1}\) are joined in \(G_K\) inside \(I\).

On this event, if no cluster of \(I\) in \(G_K\) contains \(T(V)\) for at least \((1-3\delta)2^{i_1}\) of the good \(V\), then more than \(\delta2^{i_1}\) blocks are not good, or the good ones split into two sets with at least \(\delta2^{i_1}\) elements each and without neighbours in each other. In the second case at least \(c_\delta2^{i_1}/\sqrt{i_1}\) blocks are not good, by Lemma~\ref{lem:harper}. Both cases are excluded if \(\sqrt{\eps_1}<\min(\delta,c_\delta/\sqrt{i_1})\). This holds for large \(i_1\), since \(\eps_1=C2^{-\eta i_1/10}\) with \(C\) independent of \(i_1\). So with probability at least \(1-\sqrt{\eps_1}-o(1)\) there is a cluster \(T\) of \(I\) with \(|(F\cap I)\setminus T|\le(3\delta+5\delta)N/Q\le\eps N/Q\). For large \(i_1\) and then large \(k\) this probability is at least \(1-\eps\), and \(L/N\le k^{-2}\). This proves Proposition~\ref{prop:slow}, and with it Theorem~\ref{thm:slow}.\qed

\section{Slowly decaying couplings}\label{sec:heavy}

If \(J_{2^j}\) decays more slowly than every exponential, then the couplings beyond \(N=2^s\) have a much larger sum than \(J_N\). A cluster that is large enough to be controlled by the coupling at distance \(N\) is so large that it uses edges beyond \(N\). So we choose two lengths, \(D=2^r\) and a much larger \(2^w\). In the graph on an interval of length \(2^w\) we show that most points of \(F\) in a subinterval of length \(D\) are in one cluster, comparing only points at distances below \(D\). A reserved layer of edges longer than \(D\) then joins these clusters. The second step is the same for all theorems of this and the next section, and we begin with it.

\subsection{From blocks to a large interval}

Let \(\theta=\theta(\lambda)>0\), \(K=\lambda J\), \(\eps\in(0,1)\), and
\[
 \delta_2=\min\bigl(\eps/8,\ \theta^2/64\bigr),\qquad\rho_0=\min\bigl(\eps/16,\ 1/16\bigr).
\]

\begin{lemma}\label{lem:assembly}
There is \(w_0<\infty\), depending on \(\eps\) only, with the following property. Let \(Q,L,n_1\) be as in Section~\ref{sec:inputs} with \(\Pp_\lambda(\chi(0)=1)\ge\theta/2\). Let \(D=2^r\ge L\), \(w\ge r+2\), \(m'=\lceil2\log_2w\rceil\), \(s=w+1+m'\), \(N=2^s\) and \(I=(0,N]\). Let \(\Lambda\le K\) be a kernel with \(\Lambda_d=0\) unless \(d=2^j\) with \(r\le j<s\), let \(H=K-\Lambda\), and
\[
 e_1=\exp\Bigl(-\frac{\theta^4D}{32L}\Bigr)+\max_{r\le j<s}\exp\Bigl(-\frac{\theta^2}{16Q}\Lambda_{2^j}D\Bigr).
\]
Suppose that \(w\ge w_0\) and \(w^4e_1\le1/w_0\), and that for some \(a\) with \(1\le a\le2^{w-r}-2\) and \(V_*=(aD,(a+1)D]\)
\[
 \Pp\bigl(\text{some cluster }T\text{ of }G_H\text{ on }(0,2^w]\text{ satisfies }|(F\cap V_*)\setminus T|\le\delta_2D/Q\bigr)\ge1-\rho_0 .
\]
Then \eqref{eq:one} holds.
\end{lemma}

Here and below a cluster of \(G_H\) on an interval \(Y\) is a cluster of the graph induced by \(G_H\) on \(Y\).

\begin{proof}
Let \(G_K=G_H\cup G'\), where \(G'\) is independent of \(G_H\) and has the kernel \(\Lambda\). The edges of \(G'\) are longer than \(L/2\), so \(\chi\) is determined by \(G_H\). For \(V=V_*+g\), \(g\in D\Z\), let \(Y(V)=(0,2^w]+g\) be the window of \(V\). Call \(V\) \emph{good} if some cluster \(T(V)\) of \(G_H\) on \(Y(V)\) satisfies \(|(F\cap V)\setminus T(V)|\le\delta_2D/Q\); let \(T(V)\) be chosen by a fixed rule. All \(V\) are good with the same probability, which is at least \(1-\rho_0\). Since \(V_*\) is not the first or last interval of length \(D\) in \((0,2^w]\) and \(L/4\le D\), this depends only on the edges of \(G_H\) inside \(Y(V)\).

\emph{Two good blocks.} Let \(V\) and \(V'=V+2^j\), \(r\le j<s\), have their windows in \(I\). We claim that
\begin{equation}\label{eq:join}
 \Pp\bigl(V,V'\text{ are good, and }T(V),T(V')\text{ are not in the same cluster of }I\text{ in }G_K\bigr)\le e_1 .
\end{equation}
Let \(X\) be the number of \(x\in V\cap Q\Z\) with \(\chi(x)=\chi(x+2^j)=1\). Since \(2^j\ge D\ge L\), the two events are independent, and \(X\) has mean \(\vartheta^2D/Q\) with \(\vartheta=\Pp_\lambda(\chi(0)=1)\). The number \(X\) is a sum over the \(L/Q\) classes of \(x\) modulo \(L\), and in each class there are \(D/L\) independent terms. By Hoeffding's inequality and the convexity of the exponential function, \(X\ge\vartheta^2D/(2Q)\) outside an event of probability at most \(\exp(-\vartheta^4D/(2L))\). If \(V\) and \(V'\) are good, then at least \((\vartheta^2/2-2\delta_2)D/Q\ge\vartheta^2D/(4Q)\) of these \(x\) have \(x\in T(V)\) and \(x+2^j\in T(V')\). Since \(G'\) is independent of \(G_H\), the two clusters are not joined by an edge of \(G'\) with probability at most \(\exp(-\Lambda_{2^j}\vartheta^2D/(4Q))\). As \(\vartheta\ge\theta/2\), this proves \eqref{eq:join}.

\emph{All of \(I\).} The intervals \(V\subset I\) are \(V_{u,z}=(0,D]+Du+2^{w+1}z\) with \(0\le u<2^{w+1-r}\), \(0\le z<2^{m'}\). Read \(u\) and \(z\) in binary. A change of one digit moves the interval by \(2^j\) with \(r\le j<s\). For fixed \(u\) the windows of the \(V_{u,z}\) are disjoint, since they have length \(2^w\). So \(S_u=\{z:V_{u,z}\text{ is good}\}\) contains each \(z\) independently and with the same probability, which is at least \(1-\rho_0\ge\frac12\). The windows lie in \(I\) unless \(z\) is \(0\) or \(2^{m'}-1\). Let \(B_0\) be the set of these two. Let \(\tau\) be the constant of Lemma~\ref{lem:sites} for \(p_0=\frac12\) and \(\delta_1=\rho_0\). Call \(u\) \emph{fine} if
\begin{itemize}
\item \(S_u\) has the property in Lemma~\ref{lem:sites}, and \(|S_u|\ge(1-2\rho_0)2^{m'}\);
\item \(T(V_{u,z})\) and \(T(V_{u,z'})\) are in the same cluster of \(I\) in \(G_K\) whenever \(z,z'\in S_u\setminus B_0\) differ in one digit.
\end{itemize}
By Hoeffding's inequality and \eqref{eq:join}, for large \(w\) the probability that \(u\) is not fine is at most
\[
 \exp(-2^{m'/2})+\exp(-2\rho_0^22^{m'})+m'2^{m'}e_1\le e^{-w}+e^{-2\rho_0^2w^2}+w^{5/2}e_1 .
\]
Let \(u\) be fine. For large \(w\) we have \(|B_0|=2\le\tau2^{m'}/m'\). So some component \(S_u'\) of \(S_u\setminus B_0\) contains all but at most \(\rho_02^{m'}\) points of \(S_u\), and there is a cluster \(T_u\) of \(I\) in \(G_K\) with \(T(V_{u,z})\subset T_u\) for all \(z\in S_u'\).

Let \(u,u'\) be fine and differ in one digit. The sets \(S_u'\) and \(S_{u'}'\) have at least \((1-3\rho_0)2^{m'}\) elements each, and \(6\rho_0<1\), so they have a common element \(z\). By \eqref{eq:join} for all \(z\), \(T_u=T_{u'}\) outside an event of probability at most \(2^{m'}e_1\).

Let \(u,u'\) be independent and uniform, and change the digits of \(u\) one after the other into those of \(u'\). There are at most \(w\) digits, and each intermediate point is uniform. So the probability that \(u\) or \(u'\) is not fine or \(T_u\ne T_{u'}\) is at most
\[
 (w+1)\bigl(e^{-w}+e^{-2\rho_0^2w^2}+w^{5/2}e_1\bigr)+w2^{m'}e_1\le(\eps/16)^2
\]
if \(w\ge w_0\), \(w^4e_1\le1/w_0\) and \(w_0\) is large. As in Section~\ref{sec:slow}, with probability at least \(1-\eps/16\) there is a cluster \(T\) of \(I\) in \(G_K\) with \(T_u=T\) for all but a proportion \(\eps/16\) of the \(u\), where these \(u\) are fine. Then \(T\) contains \(T(V_{u,z})\) for all but a proportion \(\eps/16+3\rho_0\) of all \((u,z)\), and
\[
 |(F\cap I)\setminus T|\le(\delta_2+3\rho_0+\eps/16)N/Q\le\eps N/Q .\qedhere
\]
\end{proof}

\subsection{Points that differ in several digits}

\begin{lemma}\label{lem:path}
Let \(Y\) be a finite interval, let \(y_0,\dots,y_n\in Y\) be such that the pairs \(\{y_{i-1},y_i\}\), \(1\le i\le n\), are different, and suppose that each of them is open in \(G_H\) with probability at least \(p_*\in(0,1]\). Let \(\cl_x\) be the cluster of \(x\) in \(G_H\) on \(Y\), and for \(x,y\in Y\) let \(\mathcal D(x,y)\) be the event that \(\cl_x\ne\cl_y\), \(|\cl_x|\ge M\) and \(|\cl_y|\ge M\). Then
\[
 \Pp\bigl(\mathcal D(y_0,y_n)\bigr)\le\sum_{0\le i<k\le n}\Bigl(\frac2{p_*}\Bigr)^{k-i-1}\Pp\bigl(\mathcal D(y_{k-1},y_k)\bigr).
\]
\end{lemma}

\begin{proof}
On \(\mathcal D(y_0,y_n)\) let \(i\) be the largest index with \(y_i\in\cl_{y_0}\), and let \(k\) be the smallest index \(k>i\) with \(|\cl_{y_k}|\ge M\). It exists, since \(n\) has this property. By the choice of \(i\), \(\cl_{y_k}\ne\cl_{y_0}\). For \(i<l<k\) the cluster of \(y_l\) has fewer than \(M\) points. Now open all pairs \(\{y_{l-1},y_l\}\), \(i<l<k\), that are closed. Their ends are among \(y_i,\dots,y_{k-1}\), and none of these points lies in \(\cl_{y_k}\). So afterwards the cluster of \(y_k\) is unchanged, and \(y_{k-1}\) is in the cluster of \(y_0\), which has at least \(M\) points and is different from it. So \(\mathcal D(y_{k-1},y_k)\) occurs in the new configuration. For given \(i,k\) and a given set \(S\) of pairs that were opened, the map between configurations is injective, and the probability of a configuration is at most \(p_*^{-|S|}\) times that of its image. There are at most \(2^{k-i-1}\) sets \(S\).
\end{proof}

\begin{proposition}\label{prop:digits}
Let \(\theta=\theta(\lambda)>0\), \(\eps\in(0,1)\), and \(Q=2^{j_0}\) with \(J_{2^j}>0\) for all \(j\ge j_0\). There are \(n_1\), \(L\) and \(C_3\) with \(\Pp_\lambda(\chi(0)=1)\ge\theta/2\) and the following property. For \(r>j_0\) let
\[
 p_r=\min_{j_0\le j<r}\bigl(1-\exp(-\lambda J_{2^j})\bigr).
\]
Suppose that for infinitely many \(r\) there are \(M=M(r)\) and \(w=w(r)\ge r+2\) such that, with \(s=w+1+\lceil2\log_2w\rceil\),
\begin{enumerate}[label=(\alph*)]
\item \((r/p_r)^{C_3\sqrt r}\le M\le2^{r/8}\), and \(w\le2^r\);
\item \(M\,2^{-w}\Phi(2^w)\to0\) as \(r\to\infty\) along these \(r\);
\item \(J_{2^j}\ge2^{-r/2}\) for \(r\le j<s\).
\end{enumerate}
Then \eqref{eq:one} holds with \(N=2^s\) for all large \(r\) of this kind.
\end{proposition}

\begin{proof}
Let \(\delta_2,\rho_0\) be as above and \(\eps'=\delta_2\rho_0/32\). Choose \(n_1\) with \(\Pp_\lambda(n_1\le|\cl_0|<\infty)\le\eps'\). As \(L\to\infty\), \(\Pp_\lambda(\chi(0)=1)\) tends to \(\Pp_\lambda(|\cl_0|\ge n_1)\ge\theta\). So there is a power of two \(L\ge4Q\) with \(\Pp_\lambda(\chi(0)=1)\ge\theta/2\). If \(\chi(x)=1\), then \(|\cl_x^K|\ge n_1\), and hence
\begin{equation}\label{eq:finite}
 \Pp_\lambda\bigl(\chi(0)=1,\ |\cl_0^K|<\infty\bigr)\le\eps' .
\end{equation}
Now \(n_1\) and \(L\) are fixed. Constants \(C,c\) may depend on them and on \(\lambda,J,Q,\theta,\eps\), but not on \(r\).

Let \(R=r-j_0\) and \(\alpha=\delta_2/6\). By concentration of measure there is \(C_2=C_2(\delta_2)\ge1\) such that for every \(S\subset\{0,1\}^R\) with \(|S|\ge\alpha2^R\) at most \(\frac\alpha22^R\) points have Hamming distance more than \(n:=\lceil C_2\sqrt r\rceil\) from \(S\). Indeed, let \(f\) be the distance to \(S\) and \(\mu\) its mean. McDiarmid's inequality \cite{McD} gives \(\alpha\le\Pp(f=0)\le\exp(-2\mu^2/R)\) and \(\Pp(f\ge\mu+t)\le\exp(-2t^2/R)\). Let \(C_3=16C_2+2\).

Let \(r\) be as in the proposition, \(D=2^r\) and \(Y=(0,2^w]\). Let \(\Lambda_{2^j}=2^{-r/4}K_{2^j}\) for \(r\le j<s\) and \(0\) elsewhere, and \(H=K-\Lambda\), \(G_K=G_H\cup G'\) as in Lemma~\ref{lem:assembly}. By (c), \(\Lambda_{2^j}D\ge\lambda2^{r/4}\) for \(r\le j<s\). So \(e_1\le\exp(-c2^r)+\exp(-c2^{r/4})\), and \(w^4e_1\to0\) since \(w\le2^r\). It remains to find \(V_*\).

\emph{Most points of \(F\) are in large clusters.} Let \(\cl_x\) be the cluster of \(x\) in \(G_H\) on \(Y\), and \(\mathcal A=\{x\in Y\cap Q\Z:|\cl_x|\ge M\}\). If \(|\cl^K_x|=\infty\) and \(|\cl_x|<M\), then an edge of \(G'\), or an edge of \(G_H\) that leaves \(Y\), has an end in \(\cl_x\). These edges are independent of \(G_H\) on \(Y\). Let \(g(z)\) be their mean number at \(z\). Then
\begin{align*}
 \sum_{x\in Y}\Pp\bigl(|\cl^K_x|=\infty,\ |\cl_x|<M\bigr)&\le\sum_{z\in Y}g(z)\sum_{x\in Y}\Pp\bigl(z\in\cl_x,\ |\cl_x|<M\bigr)\\
 &\le M\sum_{z\in Y}g(z)\le M\bigl(2\lambda\Phi(2^w)+C2^{w-r/4}\bigr).
\end{align*}
By (a) and (b) this is \(o(2^w)\). With \eqref{eq:finite} we get \(\E|(F\cap Y)\setminus\mathcal A|\le2\eps'2^w/Q\) for large \(r\).

\emph{Bad pairs.} Cut \(Y\) into intervals \(V\) of length \(D\), and write \(V\cap Q\Z=\{x_0+Qu:u\in\{0,1\}^R\}\), where \(u\) is read in binary. For a set \(S\) of digits let \(x^S\) be the point obtained from \(x\) by changing the digits in \(S\). If we change these digits one after the other in increasing order, we get a path from \(x\) to \(x^S\) that stays in \(V\), and its steps are different powers of two in \([Q,D)\). At these distances \(H=K\), so each pair is open with probability at least \(p_r\). Call \((x,S)\) bad if \(|S|\le n\) and \(\mathcal D(x,x^S)\) occurs. For fixed \(S\) and \(k\) the map from \(x\) to the point \(y_{k-1}\) of the path is injective, and each pair \(\{y,y+2^j\}\) is \(\{y_{k-1},y_k\}\) for at most two \(x\). So by Lemmas~\ref{lem:path} and~\ref{lem:ghost}
\[
 \E\,\#\{\text{bad }(x,S):x\in Y\cap Q\Z\}\le(r+1)^n\,n^2\Bigl(\frac2{p_r}\Bigr)^n22\cdot2^wM^{-1/2}.
\]
Here \((p_rM)^{-1/2}\) was estimated by \(p_r^{-1}M^{-1/2}\). For large \(r\) we have \(n\le2C_2\sqrt r\), and the right side is at most \(2^w(r/p_r)^{4n}M^{-1/2}\le2^w(r/p_r)^{-\sqrt r}\le2^wr^{-\sqrt r}\).

\emph{One interval.} Let \(V\) be such that \(|(F\cap V)\setminus\mathcal A|\le\delta_2D/(2Q)\), but no cluster of \(G_H\) on \(Y\) contains all but \(\delta_2D/Q\) points of \(F\cap V\). Then no cluster contains all but \((\delta_2/2)2^R\) points of \(\mathcal A\cap V\). So \(\mathcal A\cap V\) can be divided into two sets \(\mathcal A_1,\mathcal A_2\) with at least \(\alpha2^R\) points each such that no cluster meets both. Indeed, if some cluster contains at least \(\alpha2^R\) points of \(\mathcal A\cap V\), take it. Otherwise collect clusters until there are at least \(\alpha2^R\) points; there are then at most \(2\alpha2^R\). By the choice of \(n\) at least \(\frac\alpha22^R\) points of \(\mathcal A_2\) have distance at most \(n\) from \(\mathcal A_1\). So there are at least \(\frac\alpha22^R\) bad pairs \((x,S)\) with \(x\in V\).

By Markov's inequality, on average over all \(V\subset Y\), the probability that no cluster \(T\) of \(G_H\) on \(Y\) satisfies \(|(F\cap V)\setminus T|\le\delta_2D/Q\) is at most
\[
 \frac{4\eps'}{\delta_2}+\frac{12Q}{\delta_2}r^{-\sqrt r}\le\frac{\rho_0}8+o(1).
\]
There are at least four intervals \(V\), so the average over those that are not the first or the last is at most twice as large. Hence for one of these, \(V_*\), the probability is at most \(\rho_0\), and Lemma~\ref{lem:assembly} applies.
\end{proof}

\subsection{Proof of Theorem \ref{thm:heavy}}

We have \(2^jJ_{2^j}\to\infty\), so \(\lambda_c<\infty\) by Corollary~\ref{cor:finite}. Let \(\theta(\lambda)>0\). Choose \(j_0\) such that \(J_{2^j}\ge cj^{-b}\) for \(j\ge j_0\), let \(Q=2^{j_0}\), and take \(\eps\) from Proposition~\ref{prop:criterion}. We check the conditions of Proposition~\ref{prop:digits} for all large \(r\), with
\[
 M=(r/p_r)^{C_3\sqrt r},\qquad w=\lceil M^{4/a}\rceil .
\]
We have \(p_r\ge c'r^{-b}\), so \(\log M\le C\sqrt r\log r\). Hence \(M\) and \(w\), and also every fixed power of \(s\), are at most \(2^{o(r)}\), and (a) holds. Also \(w\ge r+2\). As \(J_{2^j}\ge cs^{-b}\) for \(j<s\), (c) holds. Finally
\[
 2^{-w}\Phi(2^w)=\sum_d\min(d2^{-w},1)J_d\le2^{-w/2}\sum_dJ_d+\sum_{d>2^{w/2}}J_d\le Cw^{-a}\le CM^{-4},
\]
which gives (b). So \eqref{eq:one} holds for all large \(r\). Since \(L\) is fixed and \(2^jJ_{2^j}\to\infty\), Proposition~\ref{prop:criterion} gives \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\).\qed

\subsection{Proof of Theorem \ref{thm:middle}(ii)}

By assumption \(0\le g(j+1)-g(j)\le\log2\) for \(j\ge j_1\). Let \(r\to\infty\) along a sequence with \(g(r)/\sqrt r\to0\). Then \(u_r=2^re^{-g(r)}\to\infty\) along this sequence, and as \(u\) is nondecreasing from \(j_1\) on, \(u_j\to\infty\). So \(\lambda_c<\infty\) by Corollary~\ref{cor:finite}. Let \(\theta(\lambda)>0\), \(j_0=\max(j_1,1)\), \(Q=2^{j_0}\), and take \(\eps\) from Proposition~\ref{prop:criterion}. As \(g\) is nondecreasing on \([j_1,\infty)\), \(p_r\ge ce^{-g(r)}\). Let
\[
 M=(r/p_r)^{C_3\sqrt r},\qquad w=\min\{j\ge j_1:g(j)\ge4\log M\}.
\]
Then \(\log M\le C\sqrt r\,(g(r)+\log r+1)=o(r)\) along the sequence. Since \(g(r)=o(\sqrt r)\) and \(\log M\ge\sqrt r\), and since the steps of \(g\) are at most \(\log2\), we have \(w\ge r+2\) for large \(r\). By minimality \(g(w)\le4\log M+1=o(r)\), and \(\log w\le g(w)/3=o(r)\) since \(g(w)\ge3\log w\). This gives (a). For \(r\le j<s\) we have \(g(j)\le g(s)\le g(w)+s-w=o(r)\), which gives (c). For (b), \(e^{-g(i)/2}\le i^{-3/2}\) for large \(i\), so
\[
 \sum_{i>w}e^{-g(i)}\le e^{-g(w)/2}\sum_{i>w}e^{-g(i)/2}\le Ce^{-g(w)/2} .
\]
As \(u\) is nondecreasing from \(j_1\) on, \(u_i\le Cu_w\) for all \(i\le w\), and so
\[
 \sum_{i\le w}2^{i-w}J_{2^i}\le CwJ_{2^w}=Cwe^{-g(w)}\le Ce^{-g(w)/2},
\]
because \(w\le e^{g(w)/3}\). The two sums together are \(2^{-w}\Phi(2^w)\), so \(M2^{-w}\Phi(2^w)\le CMe^{-g(w)/2}\le CM^{-1}\to0\). So Proposition~\ref{prop:digits} gives \eqref{eq:one} for all large \(r\) of the sequence, and the claim follows from Proposition~\ref{prop:criterion}.\qed

\section{Between \texorpdfstring{\(e^{-c\sqrt j}\)}{exp(-c sqrt j)} and \texorpdfstring{\(e^{-j/3}\)}{exp(-j/3)}}\label{sec:middle}

In this section we prove Theorem~\ref{thm:middle}(i). So let \(J_{2^j}=e^{-g(j)}\) with \(c_0\sqrt j\le g(j)\le j/3\) for large \(j\), and \(0\le g(j+1)-g(j)\le\log2\) for \(j\ge j_1\). Then \(u_j\ge2^je^{-j/3}\to\infty\), so \(\lambda_c<\infty\) by Corollary~\ref{cor:finite}. Let \(\theta=\theta(\lambda)>0\), \(K=\lambda J\), \(j_0=\max(2,j_1)\) and \(Q=2^{j_0}\). By Proposition~\ref{prop:criterion} it is enough to show that for every \(\eps\in(0,1)\) and \(R_0<\infty\) there are arbitrarily large \(s\), a power of two \(L\in[4Q,2^s/R_0]\) and \(n_1>0\) with \(\Pp_\lambda(\chi(0)=1)\ge\theta/2\) and \eqref{eq:one}.

\subsection{Parameters}

Let \(\delta_2,\rho_0\) be as in Section~\ref{sec:heavy}, \(\delta=\delta_2/4\), and let \(\tau\) be the constant of Lemma~\ref{lem:sites} for \(p_0=\theta/2\) and \(\delta_1=\delta\). Let \(\kappa>0\) be a small constant, fixed at the end. Constants \(C,c>0\) may depend on \(\lambda,J,c_0,\theta,\eps\), and so on \(\delta\) and \(\tau\), but not on \(\kappa\) or on the scale \(r\).

For large \(j\) we have
\begin{equation}\label{eq:tails}
 2^{-j}\Phi(2^j)\le Cj^2J_{2^j}.
\end{equation}
Indeed, \(u_i\le Cu_j\) for \(i\le j\), so \(\sum_{i\le j}2^{i-j}J_{2^i}\le CjJ_{2^j}\). With \(i_0=\lceil j^2/c_0^2\rceil\) we have \(\sum_{i>j}e^{-g(i)}\le i_0e^{-g(j)}+\sum_{i>i_0}e^{-c_0\sqrt i}\le Cj^2e^{-g(j)}+Cje^{-j}\), and \(e^{-j}\le e^{-g(j)}\).

For a large integer \(r\) let
\begin{itemize}
\item \(m=\lceil4\log_2\log r\rceil\), \(l=r-m\), \(L=2^l\), \(D=2^r\);
\item \(n_1=r^{-3}e^{g(l)}\) and \(M=r^8e^{g(r)}\);
\item \(w=\min\{j\ge j_1:g(j)\ge g(r)+14\log r\}\), \(m'=\lceil2\log_2w\rceil\), \(s=w+1+m'\), \(N=2^s\), \(I=(0,N]\);
\item \(\Lambda_{2^j}=fK_{2^j}\) for \(r\le j<s\) and \(\Lambda_d=0\) for all other \(d\), where \(f=r^{-10}e^{-g(r)}\), and \(H=K-\Lambda\), \(G_K=G_H\cup G'\) as in Lemma~\ref{lem:assembly}.
\end{itemize}
As \(g(j)\ge c_0\sqrt j\) and \(g(r)\le r/3\), we have \(w\le Cr^2\). As the steps of \(g\) are at most \(\log2\), \(w\ge r+2\), \(g(w)\le g(r)+14\log r+1\) and \(g(s)\le g(r)+C\log r\). By Lemma~\ref{lem:local} and \eqref{eq:tails},
\[
 \vartheta:=\Pp_\lambda(\chi(0)=1)\ge\theta-8\lambda n_1\Phi(L)/L\ge\theta-C/r\ge\theta/2 .
\]
In the notation of Lemma~\ref{lem:assembly}, \(D/L=2^m\ge\log^4r\), and for \(r\le j<s\)
\[
 \Lambda_{2^j}D\ge\lambda r^{-10}2^re^{-g(r)-g(s)}\ge r^{-C}2^re^{-2r/3}\ge e^{r/50}
\]
for large \(r\), since \(\log2-\frac23>\frac1{40}\). So \(e_1\le\exp(-c\log^4r)+\exp(-ce^{r/50})\), and \(w^4e_1\to0\) as \(r\to\infty\). To apply the lemma we have to find \(V_*\).

\subsection{The choice of the scale}

\begin{lemma}\label{lem:scale}
Let \(\rho(r)=\Pp_\lambda(n_1(r)\le|\cl_0|<M(r))\). For every \(\kappa>0\) there are arbitrarily large \(r\) with
\[
 \rho(r)\le\frac\kappa{\sqrt r\,\log\log r}.
\]
\end{lemma}

\begin{proof}
Since \(g(l)\ge g(r)-m\), the logarithms of \(n_1(r)\) and \(M(r)\) lie in \([g(r)-4\log r,\ g(r)+8\log r]\) for large \(r\). Start with a large \(r_1\), and let \(r_{i+1}\) be the least \(r>r_i\) with \(g(r)\ge g(r_i)+12\log r\). It exists, since \(g(r)\ge c_0\sqrt r\) for large \(r\). The intervals \([n_1(r_i),M(r_i))\) are disjoint, because \(g(r_{i+1})-4\log r_{i+1}\ge g(r_i)+8\log r_i\). So \(\sum_i\rho(r_i)\le1\). By minimality \(g(r_{i+1})\le g(r_i)+12\log r_{i+1}+1\), and so
\[
 c_0\sqrt{r_i}\le g(r_i)\le g(r_1)+13\,i\log r_i .
\]
Hence \(\sqrt{r_i}\le Ci\log r_i\), so \(\log r_i\le C\log i\) and \(\sqrt{r_i}\log\log r_i\le Ci\log i\,\log\log i\) for large \(i\). As \(\sum_i1/(i\log i\,\log\log i)=\infty\), it is not possible that \(\rho(r_i)>\kappa/(\sqrt{r_i}\log\log r_i)\) for all large \(i\).
\end{proof}

From now on \(r\) is a scale as in the lemma, as large as needed.

\subsection{An interval of length \texorpdfstring{\(D\)}{D}}

Let \(Y=(0,2^w]\), and let \(\cl_x\) be the cluster of \(x\) in \(G_H\) on \(Y\). Call \(x\in Y\cap Q\Z\) \emph{small} if \(\chi(x)=1\) and \(|\cl_x|<M\). If \(\chi(x)=1\), then \(|\cl^K_x|\ge n_1\). So for a small \(x\) either \(n_1\le|\cl^K_x|<M\), or \(|\cl_x|<M\le|\cl^K_x|\). In the second case some edge of \(G'\), or some edge of \(G_H\) that leaves \(Y\), has an end in \(\cl_x\). As in the proof of Proposition~\ref{prop:digits}, the sum over \(x\in Y\) of the probabilities of this is at most
\[
 M\Bigl(2\lambda\Phi(2^w)+2\cdot2^wf\lambda\sum_dJ_d\Bigr)\le Cr^{-2}2^w .
\]
Here we used that \(M2^{-w}\Phi(2^w)\le Cr^8e^{g(r)}w^2e^{-g(w)}\le Cr^{8+4-14}\) by \eqref{eq:tails}, and \(Mf=r^{-2}\). So the mean number of small \(x\) is at most \((\rho(r)+Cr^{-2})2^w/Q\).

Let \(d=2^i\), \(j_0\le i<r\). Then \(H_d=K_d\ge\lambda e^{-g(r)}\), and by Lemma~\ref{lem:ghost} the mean number of \(x\) with \(x,x+d\in Y\), \(\cl_x\ne\cl_{x+d}\) and \(|\cl_x|,|\cl_{x+d}|\ge M\) is at most \(C2^wr^{-4}\). We call such pairs \(\{x,x+d\}\) \emph{split}.

Cut \(Y\) into intervals \(V\) of length \(D\). In the following averages over \(V\) are over those that are neither the first nor the last; there are at least \(\frac12 2^{w-r}\) of them. Write
\[
 V\cap Q\Z=\{x_0+Qu+Lz:u\in\{0,1\}^\ell,\ z\in\{0,1\}^m\},\qquad2^\ell=L/Q,
\]
where \(u\) and \(z\) are read in binary. For given \(u\) let \(F_u=\{z:\chi(x_0+Qu+Lz)=1\}\). Its points are present independently with probability \(\vartheta\ge\theta/2\). Let \(B_u\) be the set of the \(z\in F_u\) whose point is small, or belongs to a split pair with the point of some \(z'\in F_u\) that differs from \(z\) in one digit. Call \(u\) \emph{good} if \(F_u\) has the property in Lemma~\ref{lem:sites} and \(|B_u|\le\tau2^m/m\). The mean proportion of \(u\) that are not good, averaged over \(V\), is at most
\[
 \exp(-2^{m/2})+C\frac m\tau\bigl(\rho(r)+r^{-2}+mr^{-4}\bigr)\le\frac{C\kappa}{\sqrt r}
\]
for large \(r\), since \(2^{m/2}\ge\log^2r\) and \(m\le C\log\log r\). For good \(u\) consider the component of \(F_u\setminus B_u\) in Lemma~\ref{lem:sites}. Its points are not small, and two neighbours in it do not form a split pair. So they all lie in one cluster \(T_u\) of \(G_H\) on \(Y\). It has at least \(M\) points and contains the points of all but \(\delta2^m\) elements of \(F_u\).

Let \(u,u'\) be good and different in digit \(i\) only, with \(T_u\ne T_{u'}\). As in Section~\ref{sec:slow}, outside an event of probability at most \(\exp(-c2^m)\), at least \(\vartheta^22^m/4\) values of \(z\) have \(\chi(x_0+Qu+Lz)=\chi(x_0+Qu'+Lz)=1\), and at least \((\vartheta^2/4-2\delta)2^m\ge\vartheta^22^m/8\) of them give points in \(T_u\) and \(T_{u'}\), that is split pairs at distance \(Q2^i\). So the mean number of such \((u,i)\), divided by \(2^\ell\) and averaged over \(V\), is at most \(C\ell(r^{-4}+\exp(-c2^m))\le Cr^{-2}\).

Suppose that no cluster is \(T_u\) for at least \((1-3\delta)2^\ell\) of the \(u\). Then more than \(\delta2^\ell\) of the \(u\) are not good, or the good \(u\) split into two sets with at least \(\delta2^\ell\) elements each, such that \(T_u\ne T_{u'}\) for \(u,u'\) in different sets. In the second case, by Lemma~\ref{lem:harper}, the smaller set has at least \(\frac{\sqrt3}2\delta2^\ell/\sqrt\ell\) neighbours outside, and each of them is not good or gives a pair \((u,i)\) as above. By Markov's inequality and \(\ell\le r\) the probability of all this, averaged over \(V\), is at most
\[
 C\sqrt r\Bigl(\frac\kappa{\sqrt r}+r^{-2}\Bigr)\le2C\kappa
\]
for large \(r\). Now let \(\kappa\) be so small that this is at most \(\rho_0\). Then there is an interval \(V_*\), neither the first nor the last, for which with probability at least \(1-\rho_0\) some cluster \(T\) of \(G_H\) on \(Y\) satisfies
\[
 |(F\cap V_*)\setminus T|\le4\delta D/Q=\delta_2D/Q .
\]
By Lemma~\ref{lem:assembly}, \eqref{eq:one} holds. As \(N/L\ge2^m\to\infty\) and \(L\to\infty\), this proves Theorem~\ref{thm:middle}(i).\qed

\begin{remark}
The condition \(g(j)\ge c_0\sqrt j\) enters through the choice of the scale. There are about \(g(R)/\log R\) disjoint ranges of cluster sizes for the scales \(r\le R\). For one \(R\) with \(g(R)=c\sqrt R\) this gives only the bound \(C(\log R)/\sqrt R\) for the smallest density, which is not enough. But if \(g(R)\ge c_0\sqrt R\) for all large \(R\), the divergence of \(\sum_i1/(i\log i\,\log\log i)\) gives infinitely many good scales. If \(m\) were of order \(\log r\) and not \(\log\log r\), the corresponding series would converge. This is why we need Lemma~\ref{lem:sites} for sets of proportion of order \(1/m\) and small \(m\).
\end{remark}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}